\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P14},pdfsubject={DOI: 10.5281/zenodo.23355688},pdfkeywords={CF Dependence, P14, 10.5281/zenodo.23355688}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Nm}{\operatorname{N}}\newcommand{\AGL}{\operatorname{AGL}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\title[Global arithmetic of Lucas levels]{Global irreducibility and Galois groups of Chebyshev--Lucas level polynomials}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23355688}{10.5281/zenodo.23355688}.}
\date{13 October 2026}
\begin{document}
\begin{abstract}
We study the rational levels of the Lucas polynomial
$B_n(X)=\sum_j(-1)^j\binom n{2j+1}X^j$.
Two incompatible local degree conditions prove that
$B_{p^r+1}(X)-q$ is irreducible whenever
$v_2(p^r+1-q)=0$ and $v_p(p^r+1-q)=r$, for an odd prime $p$.
A norm argument supplies a complementary criterion for exceptional even
indices that are not perfect powers. We determine explicit specialized
symmetric Galois groups, including an infinite congruence family, while
keeping their irreducibility hypotheses separate from the group arguments.
For every $n\ge5$ the generic group of $B_n(X)-q$ is the full symmetric
group. The proof uses a differential amplitude identity to produce enough
individual critical values to rule out polynomial composition; it does
not require all critical values to be distinct.
Finally, reducible and irreducible rational levels, and in a cubic example
three different Galois types, are dense inside the same interval of strict
positive interlacing. Thus local arithmetic, generic monodromy and real
root geometry control genuinely different aspects of specialization.
We further prove irreducibility for a density-one class of even
indices by a uniform analytic height bound, construct an $S_{11}$
realization without the classification of finite simple groups, and
show density of full-symmetric rational specializations.
\end{abstract}
\maketitle

\section{The question and the arithmetic mechanism}\label{sec:intro}
A real polynomial may retain simple, interlacing roots as its constant
term varies, while its rational factorization changes completely.
The purpose of this paper is to separate those two phenomena for
\begin{equation}\label{eq:definition}
 B_n(X)=\mathcal U_n(2,1+X)
       =\sum_{j=0}^{m}(-1)^j\binom n{2j+1}X^j,
 \qquad m=\left\lfloor\frac{n-1}{2}\right\rfloor,
 \qquad A_{n,q}=B_n-q,
 \qquad A_n=A_{n,1}.
\end{equation}
Here $\mathcal U_0(P,Q)=0$, $\mathcal U_1(P,Q)=1$ and
$\mathcal U_{n+1}=P\mathcal U_n-Q\mathcal U_{n-1}$.
Throughout $n\ge3$. The parameter $q$ is either a specified rational number or an
indeterminate; we will always say which.

The level $q=1$ arises from the critical equation for the universal
characteristic-function profile studied in the companion paper
\cite{P01}. The local structure of $A_n$ is developed in \cite{P03};
its related critical-value invariants and its deformations are treated
in \cite{P08,P09}. We use their proved inputs by reference rather than
repeat their arguments. The polynomial $B_n$ here is not the defect
$c^n-T_n(c)$ of \cite{P08}, so the discriminants of those two objects
must not be interchanged.

The central arithmetic step is simple to state. A rational factor must
be compatible with \emph{both} the degree divisibility at $2$ and the
complete list of local blocks at an odd prime. In Section~\ref{sec:two},
one congruence makes these requirements incompatible for an entire
rational-level family. Section~\ref{sec:norm} uses a different global
input: an inherited local product is forced to be an exact algebraic
relation, which a Kummer extension forbids. These are statements about
all possible factors, not about a selected candidate.

After irreducibility has been established, determining the Galois group
requires additional information. Section~\ref{sec:groups} isolates the
inertia and parity arguments and gives analytical treatments of their
small exceptions. Section~\ref{sec:generic} concerns a different question:
the group over the rational function field in $q$. An amplitude estimate
produces more individual critical values than a decomposable polynomial
could have. This gives the generic symmetric group, but does not impose
that group on every rational level. The density results in
Section~\ref{sec:density} make the distinction explicit.

Our methods use classical Newton polygons, ramification, norms and
permutation-group theorems. Related arithmetic for ordinary truncated
binomial polynomials is studied in \cite{LaishramYadav,KlahnTechnau};
those are not the shifted odd-binomial part in \eqref{eq:definition}.
The generalized Fibonacci results of \cite{FlorezSaunders} impose
conditions on the degrees of the recurrence coefficients that do not
hold automatically for the direction $\mathcal U_n(2,1+X)-q$.
General monodromy of polynomial compositions is studied in
\cite{BKN}. The results below concern the indicated family and precise
specializations, not a new general factorization or monodromy method.
The passage from indecomposability and suitable critical-value conditions
to full symmetric monodromy uses classical Morse-polynomial arguments;
we do not claim this general criterion as new.

We normalize every valuation by $v_\ell(\ell)=1$ and set
$v_\ell(0)=+\infty$. A factor of $A_n$ over $\Q$ is chosen primitive in
$\Z[X]$, with its sign immaterial. $S_m$ and $\operatorname{Alt}_m$ denote the symmetric and alternating
groups on $m$ letters, respectively; $A_n(X)$ always denotes a
Chebyshev--Lucas critical polynomial.

\section{One global obstruction from two local profiles}\label{sec:two}
The next theorem contains the level $q=1$ as a specialization. For
$g=1$, the dyadic profile already forces irreducibility, whereas
when $g>1$ both local profiles are used to exclude factor degrees.

\begin{theorem}[two-prime rational levels]\label{thm:two-prime}
Let $p$ be an odd prime, $r\ge1$ and $n=p^r+1$. If $q\in\Q$ satisfies
\begin{equation}\label{eq:local-levels}
 v_2(n-q)=0,\qquad v_p(n-q)=r,
\end{equation}
then $A_{n,q}$ is irreducible over $\Q$.
\end{theorem}
\begin{proof}
Put $m=(p^r-1)/2$, $a=v_2(n)$ and $g=\gcd(a,m)$.
The conditions make $q$ integral at both relevant primes; denominators
elsewhere have no effect on these local polygons.
Only the constant coefficient changes from $A_n$ to $A_{n,q}$.
Its valuation is unchanged at either prime. Thus the coefficient
profiles of \cite[Propositions~2.2 and~2.3]{P03} give the same two
polygons. More explicitly, at $2$ the endpoints are $(0,0),(m,a)$,
and all intermediate coefficients have valuation at least $a$.
Every factor degree is consequently divisible by $m/g$.

At $p$ the vertices are
\[
 (E_b,r-b),\quad E_b=(p^b-1)/2,\quad 0\le b\le r.
\]
There are exactly $r$ irreducible local blocks, of degrees
\begin{equation}\label{eq:blocks}
 e_b=\frac{p-1}{2}p^{b-1}\quad(1\le b\le r).
\end{equation}
Indeed, each edge has height one, so its reduced slope denominator is
its whole horizontal length; the factor associated with that slope
cannot split. These lengths add to $m$, leaving no unaccounted block.
This argument does not assert tame ramification of the blocks with
$b>1$.

If $g=1$, the first profile suffices. Otherwise a proper factor has
degree $km/g$, with $1\le k<g$. The second profile requires
\[
 km/g\equiv \varepsilon(p-1)/2\pmod p,
 \qquad \varepsilon\in\{0,1\},
\]
since only $e_1$ is nonzero modulo $p$.
If $r$ is even then $a=1$. If $r$ is odd then
$a=v_2(p+1)<p$. In either case $g<p$, so it is invertible modulo $p$.
As $2m\equiv-1\pmod p$, multiplication by $-2g$ yields
$k\equiv\varepsilon g\pmod p$, impossible for $0<k<g<p$.
\end{proof}

\begin{corollary}[explicit and dense levels]\label{cor:levels}
For every odd prime $p$ and $r\ge1$, $A_{p^r+1}$ is irreducible.
The same holds for the levels
\[
 q_j=\frac1{1+2p^{r+1}j},\qquad j\ge0.
\]
The entire rational set satisfying \eqref{eq:local-levels} is dense in
$\R$.
\end{corollary}
\begin{proof}
The first claim takes $q=1$. For the displayed levels,
\[
 n-q_j=p^r\frac{1+2pj(p^r+1)}{1+2p^{r+1}j},
\]
with the two factors in the fraction odd and congruent to $1$ modulo
$p$. For density, choose arbitrarily large positive denominators
$L$ coprime to $2p$, and numerators
$M\equiv nL-p^r\pmod{2p^{r+1}}$.
The nearest such $M/L$ to a prescribed real number is at distance at
most $p^{r+1}/L$, and satisfies both exact valuations.
The single sequence $q_j$ tends to zero; it is not itself dense.
\end{proof}

For example, $n=344=7^3+1$, $q=15/701$ gives $m=171$ and $g=3$.
The dyadic possibilities for a proper degree are $57,114$.
Modulo $7$ they cannot have the residue $0$ or $3$ allowed by
\eqref{eq:blocks}. No listing of all subsets of the blocks is needed.
The case $r=1$ is also the Eisenstein case already isolated in
\cite[Corollary~2.4]{P03}.

\begin{corollary}[a rational quartic family]\label{cor:S4}
If $v_2(10-q)=0$ and $v_3(10-q)=2$, then
$\Gal(A_{10,q}/\Q)=S_4$.
\end{corollary}
\begin{proof}
Irreducibility follows from Theorem~\ref{thm:two-prime}.
The complete local degrees at $3$ are $1,3$. The local Galois group
has an orbit of size three and fixes the other root, so its order is
divisible by three. Cauchy's theorem supplies a $3$-cycle; no tame
inertia assertion is needed here.
For the quartic
\[
 A_{10,q}=10X^4-120X^3+252X^2-120X+10-q,
\]
the usual resultant formula for its discriminant gives the polynomial
identity
\begin{equation}\label{eq:quartic-disc}
 \disc A_{10,q}=-10240
 (25q^3+142080q^2-5554176q-41943040).
\end{equation}
Since $q$ is a $2$-adic unit, the expression in parentheses is odd,
so $v_2(\disc A_{10,q})=11$. For example, this identity follows by writing the derivative as
$8R(X)$, $R=5X^3-45X^2+63X-15$, and reducing $A_{10,q}$
modulo $R$ to $64-q-144(X-1)^2$ in the resultant.
The discriminant is not a square in $\Q$.
A transitive subgroup of $S_4$ with an element of order three has order
divisible by $12$; it is $A_4$ or $S_4$. The nonsquare excludes $A_4$.
\end{proof}

\section{A global product obstruction for non-power indices}\label{sec:norm}
Two degree profiles need not always conflict. In this section the
additional information is the value of a rational factor at a fixed
point. It converts a very accurate local identity into an exact relation
in a cyclotomic extension.

\begin{lemma}[values of a global factor]\label{lem:values}
Let $A_n=\pm\prod_{i=1}^{s}F_i$ be its primitive factorization over
$\Z$, and put $\Lambda=2^{n-1}-1$. Then
\[
 F_i(0)\mid n-1,\quad |F_i(-1)|\ge3,\quad
 \prod_i|F_i(-1)|=\Lambda.
\]
Here $\omega$ counts distinct prime divisors. If a prime $\ell\mid\Lambda$ does not divide $n-2$, it divides
$F_i(-1)$ for exactly one index $i$. In particular
\[
 s\le\omega(\Lambda)+
 \sum_{\ell\mid\gcd(\Lambda,n-2)}\bigl(v_\ell(\Lambda)-1\bigr).
\]
For odd $n$, each $F_i$ is monic up to sign, so the products of $x$,
$1+x$ and $|1-x|$ over its roots are respectively the absolute values
of $F_i(0),F_i(-1),F_i(1)$.
\end{lemma}
\begin{proof}
Primitivity and positive simple roots are established in
\cite[Proposition~2.1]{P03}. Since
$A_n(0)=n-1$ and $A_n(-1)=2^{n-1}-1$, the divisibilities and product
are immediate. The leading coefficient of $F_i$ is a nonzero integer,
and all its roots are positive, so $|F_i(-1)|>1$. This integer divides
an odd number, hence is at least three.
Differentiating the odd-binomial sum at $-1$ gives
\[
 A_n'(-1)=-(n-2)2^{n-3}.
\]
Under the stated condition $-1$ is therefore a simple residual root.
Two factors vanishing there would contradict the product rule. Each
factor uses at least one prime divisor of $\Lambda$; a good prime can
be assigned to only one factor and a remaining prime to at most
$v_\ell(\Lambda)$ factors. This proves the bound.
The final products follow from monicity. In particular their values
divide $n-1$, $\Lambda$ and $|A_n(1)|=2^{(n-1)/2}\pm1$, respectively.
\end{proof}

\begin{theorem}[a non-power obstruction]\label{thm:nonpower}
Let $4\mid n$ and set
\[
 a=v_2(n),\quad m=n/2-1,\quad g=\gcd(a,m)>1,
 \quad M=m/g,\quad h=a/g.
\]
Assume that $n$ is not a perfect $\ell$-th power for any prime
$\ell\mid g$. Then $A_n$ is irreducible if
\begin{equation}\label{eq:normbudget}
 \left((1+n^{1/g})^{g-1}+n-1\right)^{g\varphi(g)}<2^{M+h}.
\end{equation}
In particular it suffices that
\[
 M+h>g\varphi(g)\bigl(g+\log_2 n\bigr).
\]
\end{theorem}
\begin{proof}
Here $g$ is odd. Let $t>0$ be the real $g$-th root of $n$ and
$K=\Q(\mu_g)$. We first show that $X^g-n$ is irreducible over $K$.
If $\ell\mid g$, the hypothesis gives a prime whose valuation of $n$
is not divisible by $\ell$, so $X^\ell-n$ is irreducible over $\Q$
by its single Newton slope. Its real-root field has degree $\ell$
and is not normal: the other roots are nonreal. It cannot be a subfield
of the abelian extension $K/\Q$. Thus $n$ is not an $\ell$-th power
in $K$ (multiplying a putative root by $\mu_\ell\subset K$ would give
the real root).
Since $K$ contains $\mu_g$, $K(t)/K$ is a cyclic splitting extension.
If its degree $e$ were a proper divisor of $g$, then $t^e\in K$ and
$n=(t^e)^{g/e}$ would be an $\ell$-th power in $K$ for a prime
$\ell\mid g/e$.
Consequently $[K(t):K]=g$.

Suppose $F$ is a proper primitive rational factor of $A_n$ and put
$D=|F(0)|\le n-1$. Use the dyadic classes and inherited-product theorem
of \cite[Section~3, Lemma~3.1 and Proposition~3.4]{P03}, with parameters
$(g,M,h)$ in place of $(G,Q,h)$ there.
They associate a nonempty proper Frobenius-invariant set
$Z\subset\mu_g$ to $F$, and
$R_Z(T)=\prod_{\zeta\in Z}(1-\zeta T)\in\Z[\mu_g][T]$.
Embed $K(t)$ in $\overline\Q_2$ so that $t$ is its unique root in
$\Q_2$; existence follows because taking an odd power is an
automorphism of the odd $2$-adic units.
Since $A_n(1)=-1$, Gauss's lemma gives $F(1)=\pm1$, and the cited
inherited product implies
\begin{equation}\label{eq:congprod}
 R_Z(t)\equiv\pm D\pmod{2^{M+h}}.
\end{equation}
This use of \cite{P03} precedes its additional assumption that $t$ is
an integer; that assumption is not needed for the inherited product.

The difference in \eqref{eq:congprod} is an algebraic integer.
If nonzero, its norm to $\Q$ is a nonzero integer divisible by
$2^{M+h}$: the chosen prime alone contributes at least this valuation,
and all other contributions are nonnegative. Every archimedean
conjugate has absolute value at most
$(1+n^{1/g})^{g-1}+n-1$. Condition~\eqref{eq:normbudget} is a
contradiction. Thus $R_Z(t)=\pm D$, an equation of degree $|Z|<g$
over $K$, contradicting the degree just proved.
Finally $(1+n^{1/g})^{g-1}+n-1<2^g n$, which gives the simpler
sufficient condition.
\end{proof}

For example $n=320$ is not a perfect cube and has
$a=v_2(n)=6$, $m=159$, $g=3$, $M=53$, $h=2$. It meets
the criterion~\eqref{eq:normbudget}; this gives a concrete non-power
instance of Theorem~\ref{thm:nonpower}.

The size condition expresses one comparison, between the local accuracy
and the height of a norm. It is not asserted to be optimal. Perfect
powers require a different invariant, and the theorem does not claim
to settle every exceptional even index. The moment refinements and
their specific applications belong to \cite{P03}.

\section{From irreducibility to specialized Galois groups}\label{sec:groups}
A local factor degree and a permutation cycle are not interchangeable.
We first isolate the circumstances in which inertia really fixes the
complementary roots.

\begin{lemma}[clean inertia at a divisor of an even index]\label{lem:dual}
Let $n=k\ell^b$ be even, $\ell$ odd, $b\ge1$, $\ell\nmid k$,
and $E=(\ell^b-1)/2$.
The inertia group at $\ell$ acts trivially on all but $E$ roots of $A_n$.
If $b=1$ and $\ell\ge5$, it contains an $E$-cycle fixing every other
root. If $b\ge2$, its action is nontrivial.
\end{lemma}
\begin{proof}
The exact reduction from \cite[Proposition~2.3]{P03} is
\[
 \overline A_n=(-X)^E\overline B_k^{\,\ell^b}-1.
\]
Its degree is $m-E$; $k$ is even and $\ell\nmid k$.
Its derivative is a nonzero scalar times
$X^{E-1}\overline B_k^{\,\ell^b}$, so it is separable and nonzero
at $0$. Reversing the polynomial yields a degree-$E$ factor reducing
to $X^E$ and a separable unit-root factor, whose roots lie in an
unramified extension. The latter are fixed by inertia.
The negative slopes of the reversed polynomial are those of
\cite[Proposition~2.3]{P03}, with lengths
$\ell^{j-1}(\ell-1)/2$ and height one.
For $b=1$ the only ramified block is totally tamely ramified of degree
$E$, so cyclic tame inertia acts as one $E$-cycle. For $b\ge2$ a
slope denominator greater than one forces nontrivial ramification.
No particular cycle structure of wild inertia is asserted.
\end{proof}

\begin{lemma}[dyadic parity and a Frobenius element]\label{lem:dyadic-parity}
Suppose $n$ is even, $a=v_2(n)\ge2$, $m=n/2-1$, and $\gcd(a,m)=1$.
Then
\begin{equation}\label{eq:squareclass}
 \disc A_n\equiv(-1)^{(m-1)/2}m
 \quad\pmod{(\Q_2^\times)^2}.
\end{equation}
In particular the discriminant is a square in $\Q_2$ exactly when
$m\equiv1$ or $7\pmod8$.
If $m=p$ is an odd prime, the local splitting group also contains the
permutation $j\mapsto2j$ on $\F_p$, with $0$ fixed.
\end{lemma}
\begin{proof}
The dyadic segment in \cite[Proposition~2.2]{P03} makes the root field
$L/\Q_2$ totally ramified of odd degree $m$.
A uniformizer $\pi$ has $\pi^m=2u$ for a unit $u\in\mathcal O_L$.
Hensel's lemma gives an $m$-th root of $u$ in $L$, since its residue
field is $\F_2$ and $m$ is odd. Thus $L=\Q_2(2^{1/m})$.
The discriminant of any rational power basis has the same square class
as the field discriminant. A nonmonic leading coefficient contributes
a square, so the binomial power basis gives
\[
 \disc A_n\equiv\disc(X^m-2)
 =(-1)^{m(m-1)/2}m^m2^{m-1}
 \equiv(-1)^{(m-1)/2}m.
\]
Here $m$ is odd because $4\mid n$.
For $m=p$, adjoining $\mu_p$ gives an unramified extension of degree
$\ord_p(2)$, disjoint from the totally ramified root field.
Its Frobenius extends fixing $2^{1/p}$ and sends $\zeta_p$ to
$\zeta_p^2$. On the roots $2^{1/p}\zeta_p^j$ it acts as stated.
We use only these elementary tame-extension facts; see also
\cite[Chapter~IV]{Serre}.
\end{proof}

We use three precise permutation-group inputs. Prime-degree transitive
groups are primitive. By Burnside's prime-degree theorem \cite{Mueller}, such a group
is either contained in $\AGL_1(p)$ or is doubly transitive. A doubly
transitive group of degree $s\ge38$ not containing $\operatorname{Alt}_s$ has no
nonidentity permutation supported on fewer than $s/4$ points
\cite[Theorem~3.1]{Schomburg}.
Finally, a primitive group containing a cycle with at least three fixed
points contains the alternating group
\cite[Corollary~1.3]{Jones}.
We use the latter in its stated generality; its proof uses the
classification of finite simple groups. A further specific use of
\cite[Theorem~1.2(2)]{Jones} below will be indicated.

\begin{theorem}[odd prime degree]\label{thm:odd-degree}
Let $p\ge5$ be prime. If $A_{2p+1}$ is irreducible, its Galois group
contains $\operatorname{Alt}_p$. If also $p\equiv1\pmod4$ or $p\equiv3\pmod8$, its
group is $S_p$.
\end{theorem}
\begin{proof}
Put $e=(p-1)/2$. Frobenius applied to the binomial source gives
\[
 A_{2p+1}(X)\equiv(-X)^e\bigl((-X)^{e+1}+2\bigr)\pmod p.
\]
The unit-root part is separable. The first block at $p$ has degree
$e$ and height one by \cite[Proposition~2.3]{P03}, hence is tame.
Inertia supplies an $e$-cycle fixing the other $e+1\ge3$ roots.
Irreducibility gives a primitive prime-degree group; Jones's result
gives $\operatorname{Alt}_p$.
If $p\equiv1\pmod4$, $e$ is even and this cycle is odd.
If $p\equiv3\pmod8$, the reduction
$A_{2p+1}(X-1)\equiv X^p-1\pmod2$
from \cite[Proposition~2.2]{P03} is separable.
Its Frobenius has one fixed point and $(p-1)/f$ cycles of length
$f=\ord_p(2)$. The supplementary quadratic-reciprocity formula gives
$(2/p)=-1$, so $f$ is even and $(p-1)/f$ is odd.
This permutation too is odd. In either case the group is $S_p$.
\end{proof}

\begin{corollary}[a primitive-root specialization]\label{cor:primitive-two}
If $p$ is an odd prime and $\ord_p(2)=p-1$, then $A_{2p+1}$ is
irreducible and $\Gal(A_{2p+1}/\Q)=S_p$.
\end{corollary}
\begin{proof}
The mod-$2$ factor degrees after translation are $1,p-1$.
Since the leading coefficient is a unit and the reduction is squarefree,
a proper rational factorization would have a rational root.
Such a root is a positive integer dividing $2p$, by monicity and the
positive-root theorem in \cite[Proposition~2.1]{P03}.
The same mod-$2$ reduction makes it even, leaving $2$ or $2p$.
For $p\ge5$, the positive valuation at $p$ of a root reducing to zero
is $2/(p-1)$, not the value $1$ of $2p$.

To exclude $2$ without an index bound, set $u_j=\mathcal U_{2j+1}(2,3)$.
The second-order recurrence gives
$u_{j+2}=-2u_{j+1}-9u_j$, $u_0=u_1=1$, and induction yields
\begin{equation}\label{eq:mod16}
 u_j\equiv1+2j(j-1)\pmod{16}.
\end{equation}
Indeed the proposed right sides satisfy the recurrence modulo $16$:
the discrepancy is $8(3j^2-j+2)$, divisible by $16$.
The order condition implies $(2/p)=-1$, hence $p\equiv3$ or $5\pmod8$.
Thus $A_{2p+1}(2)\equiv2p(p-1)\not\equiv0\pmod{16}$.
For $p=3$, the remaining candidate $2p=6$ has $A_7(6)=336\ne0$;
the congruence already excludes $2$. This proves irreducibility for all
stated $p$.
For $p\ge5$ use Theorem~\ref{thm:odd-degree}; for $p=3$ the separable
mod-$2$ reduction gives an odd permutation in the transitive cubic group.
\end{proof}

The corollary is a theorem for each prime satisfying its order condition.
It does not prove that there are infinitely many such primes.
The next family, defined by congruence classes, has no such issue.

\begin{theorem}[an even-index alternating subgroup]\label{thm:even-alternating}
Let $p\ge5$ be prime. If $p+1$ is neither a power of $2$ nor three
times a power of $2$, then $\Gal(A_{2p+2}/\Q)$ contains $\operatorname{Alt}_p$.
\end{theorem}
\begin{proof}
Its degree is $p$ and $a=v_2(2p+2)<p$, so the dyadic segment from
\cite[Proposition~2.2]{P03} proves irreducibility and primitivity.
If an odd prime $\ell\ge5$ divides $p+1$ to the first power,
Lemma~\ref{lem:dual} gives an $(\ell-1)/2$-cycle with at least three
fixed points; Jones's result applies.
Otherwise the hypothesis ensures that some odd prime power
$\ell^b\Vert p+1$ has $b\ge2$. By Lemma~\ref{lem:dual}, nontrivial
inertia is supported on at most
\[
 E=(\ell^b-1)/2\le(p-1)/4<p/4
\]
points, since $(p+1)/\ell^b$ is even.
For $p\ge41$, an affine group is excluded because any nonidentity affine
permutation moves at least $p-1$ points. Burnside's theorem and Bochert's
bound now give $\operatorname{Alt}_p$.

If $p<41$, an odd prime square divisor of $p+1$ can only lead to
$p+1=18$ or $36$: squares at least $25$ need an even multiple at least
$50$, and an odd prime cube needs an even multiple at least $54$.
The only prime possibility is $p=17$.
For $A_{36}$ use $7\Vert35$. Its first $7$-adic block has degree three.
To check that all other roots are unramified, write
\[
 B_5=X^2-10X+5,\quad
 b_5=1-10X+5X^2,\quad w_5=(b_5-1)/X=5(X-2).
\]
Taking the odd binomial part at $36=5\cdot7+1$ gives
\[
 \overline A_{36}=X^3H,\qquad
 H=(-1)^3\overline B_5^{\,7}+X^4\overline w_5^{\,7}.
\]
Here $H(0)\ne0$ and $H'=4X^3\overline w_5^{\,7}$.
A repeated root would satisfy $w_5=B_5=0$, impossible because
$B_5(2)=-11\not\equiv0\pmod7$.
Hence tame inertia gives a $3$-cycle fixing fourteen roots, and the
same group theorem finishes the case $p=17$.
\end{proof}

\begin{corollary}[an infinite symmetric family]\label{cor:mod8}
For every prime $p\equiv3$ or $5\pmod8$,
\[
 \Gal(A_{2p+2}/\Q)=S_p.
\]
There are infinitely many such indices.
\end{corollary}
\begin{proof}
For $p\equiv5\pmod8$, $p+1=2u$ with $u$ odd, and the excluded forms
in Theorem~\ref{thm:even-alternating} would give $p=1$ or $5$.
For $p\equiv3\pmod8$, $p+1=4u$, and the corresponding possibilities
are $p=3,11$.
For all other primes that theorem supplies $\operatorname{Alt}_p$.
Lemma~\ref{lem:dyadic-parity} gives a nonsquare discriminant:
$(-1)^{(p-1)/2}p$ is $5$ modulo $8$ in either residue class.
Thus the group is $S_p$.

Here are analytical treatments of the three exceptions.
For $p=3$, $A_8=-8X^3+56X^2-56X+7$ is Eisenstein at $7$, and
\[
 \disc A_8=2^6\,7^2\,757
\]
is not a square, since $27^2<757<28^2$. Its group is $S_3$.
For $p=5$, irreducibility at $2$ and
Lemma~\ref{lem:dyadic-parity} give a $4$-cycle, as $\ord_5(2)=4$.
Over $\F_7$,
\[
 \overline A_{12}=2(X^2+2)(X^3-2X^2+X+1).
\]
The cubic is irreducible: substituting $X=Y+3$ gives $Y^3+2Y-1$.
A root $y\in\F_7$ would be nonzero; squaring $y^3=1-2y$ and using
$y^6=1$ gives $y=1$, which is not a root. The displayed factorization
is squarefree: both factors are separable, and the cubic modulo
$X^2+2$ is $6X-2$, whose root $5$ does not satisfy $X^2+2=0$.
Thus the global group has order divisible by three.
Transitivity and the $4$-cycle make its order divisible by $60$.
A proper subgroup of that order in $S_5$ would be $A_5$, which has no
$4$-cycle. Thus the group is $S_5$.

For $p=11$, the same dyadic argument supplies a $10$-cycle, since
$\ord_{11}(2)=10$. At $3$, the unit-root reduction has the irreducible
cubic $h=X^3-X-1$ as a factor. To see this without listing residual
factors, let $\alpha$ be a root of $h$ in $\F_{27}$; $h$ has no
$\F_3$ root because $t^3-t=0$ there. Its constant term gives
$\alpha^{13}=\Nm_{\F_{27}/\F_3}(\alpha)=1$.
The identities
\[
 \overline B_8=(X-1)(X^2+1),\quad
 \overline A_{24}=-X\overline B_8^{\,3}-1,\quad
 B_8(\alpha)=-\alpha^4
\]
therefore give $A_{24}(\alpha)=0$.
The unit-root reduction is separable by Lemma~\ref{lem:dual}, so Hensel
lifting gives a cubic local orbit and $3$ divides the global group order.
By \cite[Theorem~1.2(2)]{Jones} (a classification-dependent
permutation-group input), a primitive group of degree eleven with
a $10$-cycle, unless it contains $\operatorname{Alt}_{11}$, is contained in
$\AGL_1(11)$, whose order $110$ is not divisible by three.
Consequently it contains $\operatorname{Alt}_{11}$. The odd $10$-cycle gives $S_{11}$.
This classification-dependent argument is complemented by the explicit
classification-free proof in Theorem~\ref{thm:strength-eleven}.

Finally Dirichlet's theorem gives infinitely many primes in each of
the two residue classes modulo eight. This is the only infinitude
input in the assertion.
\end{proof}

\section{The generic group from critical amplitudes}\label{sec:generic}
We now let $q$ be an indeterminate. Generic monodromy can be maximal
even when there are many reducible rational levels. The obstacle to
composition is supplied by \emph{individual} critical values: values
assumed at exactly one critical point.

\begin{lemma}[critical amplitudes]\label{lem:amplitude}
Let $n\ge5$ and $m=\lfloor(n-1)/2\rfloor$.
All critical points of $B_n$ are simple and positive. Every critical
value occurs at most twice, and at least $\lfloor m/2\rfloor$
critical values are individual.
\end{lemma}
\begin{proof}
The source identity~\cite[Equation~(2) and Proposition~2.1]{P03} is
\[
 B_n(\tan^2\theta)=
 \frac{\sin(n\theta)}{\sin\theta\cos^{n-1}\theta}.
\]
Thus its $m$ roots are exactly $\tan^2(j\pi/n)$, $1\le j\le m$.
Rolle's theorem gives precisely one simple critical point in each
successive gap; their total is the degree $m-1$ of $B_n'$.
Writing $N=(n-1)(n-2)$, the adjacent coefficient ratio gives
\begin{equation}\label{eq:ODE}
 4x(1+x)B_n''+[6+(10-4n)x]B_n'+N B_n=0.
\end{equation}
Indeed the coefficient of $x^j$ is
$(2j+2)(2j+3)b_{j+1}+(n-2j-1)(n-2j-2)b_j$, which is zero.
Define
\[
 \mathcal S(x)=B_n(x)^2+\frac{4x(1+x)}N B_n'(x)^2.
\]
Differentiating and using \eqref{eq:ODE} gives
\begin{equation}\label{eq:Sonin}
 \mathcal S'(x)=\frac{4((2n-3)x-2)}N B_n'(x)^2.
\end{equation}
It strictly decreases on $(0,2/(2n-3))$ and strictly increases
afterwards. Isolated zeros of its derivative do not prevent strictness.
At a critical point $\mathcal S=B_n^2$, while $\mathcal S(0)=n^2$.
Every absolute critical value thus occurs at most twice, and those
larger than $n$ are individual. This is a specialization of the
classical Sonin--Stoll critical-value method; see
\cite[Lemma~6.8]{KresoTichy}. We give the calculation here to track
the explicit threshold needed below.

Put $h=\lfloor m/2\rfloor$. In each of the last $h$ root gaps use
$\theta=(j+1/2)\pi/n$, $m-h\le j\le m-1$.
These angles are at least $\pi/4$. Since
$\sin\theta\cos^{n-1}\theta$ decreases on $[\pi/4,\pi/2)$,
\[
 |B_n(\tan^2\theta)|\ge2^{n/2}>n.
\]
The last inequality holds at $n=5$ and its left-to-right ratio increases
thereafter. The critical extremum in each gap has at least this
magnitude, proving the required number of individual values.
\end{proof}

\begin{lemma}[individual values obstruct composition]\label{lem:composition}
A polynomial $f$ of degree $m$ with simple critical points and at least
$\lfloor m/2\rfloor$ individual critical values is indecomposable over
$\C$.
\end{lemma}
\begin{proof}
Suppose $f=g\circ h$, $\deg g=a>1$, $\deg h=b>1$.
The identity $f'=(g'\circ h)h'$ and its simple roots imply that each
zero $z$ of $g'$ is simple and its fiber $h^{-1}(z)$ consists of $b$
distinct noncritical points of $h$. They all give the same critical
value $g(z)$ of $f$.
Only the at most $b-1$ zeros of $h'$ can therefore produce individual
critical values. But $b\le m/2$, so
$b-1<\lfloor m/2\rfloor$, a contradiction.
\end{proof}

\begin{theorem}[all-degree generic monodromy]\label{thm:generic}
For every $n\ge5$, with $m=\lfloor(n-1)/2\rfloor$,
\[
 \Gal(B_n(X)-q/\C(q))=
 \Gal(B_n(X)-q/\Q(q))=S_m.
\]
\end{theorem}
\begin{proof}
Lemmas~\ref{lem:amplitude} and~\ref{lem:composition} make $B_n$
indecomposable. The polynomial $B_n(X)-q$ is irreducible over $\C(q)$:
in $\C[X,q]$ its quotient ring is $\C[X]$, and Gauss's lemma applies.
Its monodromy is primitive. For clarity, a block system would give a
proper intermediate field between $\C(B_n)$ and $\C(X)$.
By L\"uroth's theorem it has a rational generator $h(X)$.
Writing $B_n=g\circ h$, the unique pole of $B_n$ forces $g$ to have
one pole and its fiber under $h$ to be the singleton at infinity.
After a fractional linear change both $g$ and $h$ are polynomials,
contrary to indecomposability.

There is an individual simple critical value by
Lemma~\ref{lem:amplitude}, including $m=2,3$. A small loop around it
interchanges exactly two sheets, giving a transposition.
A primitive group containing a transposition is $S_m$: the graph of
all conjugate transpositions has components forming a block system,
so it is connected, and its edge transpositions generate $S_m$.
The arithmetic group contains the geometric group and is itself a
subgroup of $S_m$; it is consequently the same group.
This argument uses no finite-simple-group classification.
\end{proof}

\begin{corollary}[the divided difference and branch discriminant]\label{cor:generic}
For $n\ge5$ the polynomial
\[
 \frac{B_n(X)-B_n(Y)}{X-Y}
\]
is absolutely irreducible. If $n\ge11$, the equation $B_n(X)=q$ is
not solvable by radicals over $\C(q)$.
If $b_m$ is the leading coefficient of $B_n$ and $c_i$ its critical
points, then
\begin{equation}\label{eq:leveldiscriminant}
 \disc_X(B_n-q)=(-1)^{m(m-1)/2}m^m b_m^{m-1}
                    \prod_{i=1}^{m-1}(B_n(c_i)-q).
\end{equation}
Each root in $q$ has multiplicity at most two and at least
$\lfloor m/2\rfloor$ roots are simple.
\end{corollary}
\begin{proof}
Adjoining one root $Y$ of $B_n(X)-q$ leaves its stabilizer $S_{m-1}$,
which is transitive on the other roots. This proves irreducibility of
the divided difference over $\C(Y)$, hence over $\C[X,Y]$ by Gauss's
lemma, since its leading coefficient in $X$ is constant.
For $m\ge5$, $S_m$ is not solvable. Finally, evaluating the resultant
of $B_n-q$ and $B_n'$ at the derivative roots gives
\eqref{eq:leveldiscriminant}; its multiplicities follow from
Lemma~\ref{lem:amplitude}.
\end{proof}

\section{Dense arithmetic types inside one real chamber}\label{sec:density}
Let $I_n$ be the maximal interval of strict positive interlacing of
$A_{n,q}$ and $A_{n+2,q}$ described in \cite[Theorem~4.2]{P09}.
That theorem supplies the real geometry, while the inclusion $[-1,1]\subset I_n$ is stated in
\cite[Corollary~4.3]{P09}; neither statement asserts irreducibility. The next two propositions give
arithmetic contrasts without reproving the interlacing theorem.

\begin{proposition}[two dense factorization types]\label{prop:density}
For every integer $n\ge5$ put $m=\lfloor(n-1)/2\rfloor\ge2$.
Reducible and irreducible rational levels of $A_{n,q}$ are both
dense in $I_n$.
\end{proposition}
\begin{proof}
Irreducible levels are dense by the full-symmetric
specialization theorem~\ref{thm:strength-hilbert} below. Its proof
uses only Theorem~\ref{thm:generic} and Hilbert irreducibility,
not this proposition.
For a prescribed $q_0\in I_n$, choose a simple real root $x_0$ of
$B_n(X)-q_0$. Approximate $x_0$ by rational $x$ and set $q=B_n(x)$.
Then $q$ is rational and tends to $q_0$, while $X-x$ divides
$A_{n,q}$; since $m\ge2$, this is a proper factorization.
A sufficiently small real neighborhood keeps $q$ inside $I_n$.
\end{proof}

Thus finitely many strict continuous tests of the real roots cannot
separate these two dense classes throughout the chamber. This statement
does not concern exact arithmetic tests, or exact equality conditions,
and does not say that every real interval has the same factorization.
The following cubic case distinguishes Galois groups as well.

\begin{proposition}[three dense cubic types]\label{prop:cubic-types}
In every nonempty open subinterval of $(-1,1)$ there are rational $q$
for which
\[
 f_q(X)=-A_{8,q}(X)/8=X^3-7X^2+7X-1+q/8
\]
is reducible, irreducible with group $C_3$, or irreducible with group
$S_3$.
\end{proposition}
\begin{proof}
Its discriminant is the exact quadratic expression
\begin{equation}\label{eq:cubicdisc}
 D(q)=\frac{32768+4352q-27q^2}{64}.
\end{equation}
Reducible density is Proposition~\ref{prop:density} with $p=7,r=1$.
If $v_7(8-q)=1$ and $v_2(8-q)=0$, the cubic is Eisenstein at $7$.
Moreover $q$ is an odd $2$-adic unit, so
$64D(q)\equiv5\pmod8$ is not a square. Its transitive group is $S_3$.
These conditions define a dense rational set by the same approximation
argument as Corollary~\ref{cor:levels}.

For cyclic levels, use the rational parametrization
\begin{equation}\label{eq:conic}
 q(t)=\frac{128(7t^2+18t+9)}{9(3t^2+1)},\qquad
 D(q(t))=\left(\frac{16(27t^2+20t-9)}{3(3t^2+1)}\right)^2.
\end{equation}
It is an identity by substitution in \eqref{eq:cubicdisc}.
At $t=3$ the denominator $3t^2+1=28$ has valuation one at $7$,
whereas $85t^2+288t+135=1764$ has valuation two. Since
\[
 8-q(t)=-\frac{8(85t^2+288t+135)}{9(3t^2+1)},
\]
these two valuations persist for $t\equiv3\pmod{7^3}$.
Every rational $t$ in that $7$-adic neighborhood therefore gives an
Eisenstein cubic and a square discriminant, hence group $C_3$.

It remains to justify density on the required \emph{real} interval.
For any $q\in(-1,1)$, the equation $q(t)=q$ is quadratic in $t$,
with discriminant $2304D(q)>0$; its leading coefficient
$896-27q$ is nonzero. Its two real roots are regular points of the
map $q(t)$, and $3t^2+1$ never vanishes on $\R$.
Rational $t\equiv3\pmod{7^3}$ are dense in $\R$ by approximation
with denominators prime to $7$. Approximating either root therefore
produces cyclic levels in every desired subinterval.
\end{proof}

As exact examples in $(-1,1)$, $q=64/127$ gives a cyclic cubic:
its constant term is $-119/127$, so it is Eisenstein at $7$, and
$D=(2968/127)^2$. The level $q=1/99$ satisfies the conditions for $S_3$.
These values illustrate formulas \eqref{eq:cubicdisc}--\eqref{eq:conic};
the density assertions do not depend on a numerical search for examples.

\section{Density-one arithmetic and a classification-free small case}
\label{sec:strength-density}
The global question is not whether the original local Newton segment
proves every single instance. The complementary nonpower obstruction
shows that local exceptions become rare for structural reasons:
large degree overwhelms the height needed in the norm argument.
A separate degree-eleven example illustrates how precise local cycle
data can replace a classification-dependent permutation theorem.

\begin{theorem}[Density-one irreducibility at even indices]
\label{thm:strength-densityone}
If $n\ge2^{19}$ is even and is not a perfect odd power
(that is, not $s^k$ for integers $s\ge2$ and odd $k\ge3$), then
$A_n$ is irreducible over $\Q$. Moreover,
\[
 \#\{n\le X: n\text{ even and } A_n\text{ reducible over }\Q\}
 =O(X^{1/3}).
\]
\end{theorem}
\begin{proof}
If $v_2(n)=1$, then
$\gcd(v_2(n),n/2-1)=1$ and the single-slope criterion of
\cite[Proposition~2.2]{P03} gives irreducibility.
Otherwise put $a=v_2(n)$, $m=n/2-1$,
$g=\gcd(a,m)$ and $L=\log_2 n$.
Because $m$ is odd, $g$ is odd. If $g=1$ the same local criterion
applies.  For $g>1$, every prime divisor of $g$ is odd, so the
nonpower hypothesis allows Theorem~\ref{thm:nonpower}.
It remains to check its explicit sufficient budget.
Since $g\le a\le L$ and $\varphi(g)\le g$,
\[
 M+h=\frac{n/2-1+a}{g}\ge\frac{n}{2g}
 \ge\frac{n}{2L},
 \qquad
 g\varphi(g)(g+L)\le2L^3.
\]
For every $L\ge19$ we have $2^L>4L^4$: at $L=19$ this is
the exact inequality $524288>521284$, and $2^L/L^4$ increases
for $L>4/\log2$. The threshold $2^{19}$ is a sufficient
height-budget cutoff, not a new arithmetic phase transition.
Hence $n/(2L)>2L^3$ and the nonpower budget holds.

Consequently any reducible even index above the fixed threshold must
be an odd perfect power $s^\ell$, with $\ell\ge3$ an odd prime.
The number of such integers not exceeding $X$ is bounded by
\[
 \sum_{\substack{3\le\ell\le\log_2 X\\\ell\text{ prime}}}
       X^{1/\ell}
 \le X^{1/3}+(\log_2 X)X^{1/5}=O(X^{1/3}).
\]
The finitely many smaller indices affect only the implicit constant.
\end{proof}

\begin{theorem}[An $S_{11}$ realization without CFSG]
\label{thm:strength-eleven}
The polynomial $A_{24}$ is irreducible, and its Galois group over
$\Q$ is $S_{11}$. This proof uses Jordan's classical theorem and does
not invoke the classification of finite simple groups.
\end{theorem}
\begin{proof}
Here $v_2(24)=3$ and $m=11$, so the dyadic criterion of
\cite[Proposition~2.2]{P03} proves irreducibility. Since the degree is prime, the
Galois action is primitive.
Reduction modulo $3$ has degree ten and the factorization into
three distinct irreducible factors
\[
 \overline A_{24}(X)=-
 (X^2+X-1)(X^3-X-1)
 (X^5-X^4-X^2-X+1)
 \quad\text{in }\F_3[X].
\]
Indeed, the quadratic has nonsquare discriminant $5\equiv2\pmod3$;
the cubic has no root because $t^3-t=0$ on $\F_3$; and the
quintic has neither a root in $\F_3$ nor a factor among the
three monic irreducible quadratics
$X^2+1$, $X^2+X-1$, and $X^2-X-1$.
To account for the missing eleventh root, consider the reciprocal
polynomial $H(Y)=Y^{11}A_{24}(1/Y)$.  Its constant and linear
coefficients are $-24$ and $2024$, respectively.
Thus $H(0)\equiv0\pmod3$ and $H'(0)\equiv2\pmod3$.
Hensel's lemma supplies a simple root in $\Q_3$.
All ten unit roots are unramified, by the squarefree reduction,
and this additional root is rational over $\Q_3$.
A Frobenius element in the global Galois group consequently has
cycle type $(1,2,3,5)$. Its tenth power is a single $3$-cycle,
fixing the other eight roots.
Jordan's classical prime-cycle theorem for primitive groups
\cite[Theorem~1.1]{Jones} implies that the Galois group contains
$\operatorname{Alt}_{11}$,
since $3\le11-3$.  The original $(1,2,3,5)$ permutation is odd,
so the group is $S_{11}$.
\end{proof}

\begin{theorem}[Dense full-symmetric specializations]
\label{thm:strength-hilbert}
For every $n\ge5$, put $m=\lfloor(n-1)/2\rfloor$.
The rational levels $q$ for which
$\Gal\bigl((B_n(X)-q)/\Q\bigr)=S_m$ form a dense subset of $\R$.
In particular they are dense in every nonempty subinterval
of the real interlacing chamber $I_n$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:generic} gives the full symmetric group over
$\Q(q)$. Fix a rational $q_0$ in a prescribed open real interval
and write $q=q_0+1/t$.
The extension $\Q(q)=\Q(t)$ preserves the generic group $S_m$.
Hilbert's irreducibility theorem in its thin-set form
\cite[Sections~3.3--3.4]{SerreTopics} gives infinitely many positive
integers $t$ with the same specialized Galois group.
These levels approach $q_0$ from above and eventually lie in the
prescribed interval.  Every open real interval contains a rational
$q_0$, which proves density.
\end{proof}

Theorem~\ref{thm:strength-hilbert} also completes the
all-degree assertion in Proposition~\ref{prop:density} without using
any finite census. A dense set of full-symmetric specializations
does not mean every rational specialization has that group. Rational-root levels from
Proposition~\ref{prop:density} remain dense and supply the opposite
arithmetic behavior.

\section{Scope and further questions}\label{sec:scope}
The local-to-global statements proved here have different inputs.
Theorem~\ref{thm:two-prime} needs only incompatible degree conditions.
Theorem~\ref{thm:nonpower} instead uses a global norm and an explicit
height comparison when local classes can be combined.
For a specialized Galois group, one must still control the action on
all complementary roots and determine parity. The generic theorem
uses a different mechanism, critical amplitudes, and leaves exceptional
rational levels entirely possible.

Several limits are deliberate. We do not classify all exceptional even
indices at $q=1$, all perfect-power cases, or the specialized Galois
group at every rational level. The norm threshold is sufficient, not
necessary. Nor do we claim that all critical values of $B_n$ are
pairwise distinct: the count of individual values is exactly what the
composition argument uses. The congruence family in
Corollary~\ref{cor:mod8} is infinite by Dirichlet's theorem, whereas no
infinitude assertion for primitive-root primes is needed in
Corollary~\ref{cor:primitive-two}.

The next arithmetic questions concern the remaining perfect-power
indices and quantitative descriptions of exceptional rational levels.
Real interlacing alone cannot answer them, as
Propositions~\ref{prop:density} and~\ref{prop:cubic-types} show.
The moment-algebra interpretation of these contrasts belongs to the
companion programme rather than to the proofs of this paper.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}